\documentclass[11pt,reqno]{amsart}
\usepackage{kiwi}
\newcommand{\kiwititle}[2]{\title[#1]{#2}\hypersetup{pdftitle={#2}}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\declaration}[1]{\par\addvspace{\smallskipamount}%
  \noindent\textit{#1.}\enspace\ignorespaces}
\kiwirunningheads
\newtheorem{mainthm}{Theorem}

\kiwititle{Analytic Jordan curves preserved by rational maps}{Analytic Jordan curves preserved by rational maps}
\kiwiauthor
\date{January 3, 2027}

\begin{document}
\begin{abstract}
Let a rational map of degree at least two carry a nonsingular real-analytic Jordan curve homeomorphically onto itself. The curve is a generalized circle or a level curve in a rotation domain. In particular a noncircular such curve is disjoint from the Julia set. We construct a surface from forward images of a Schwarz collar and analyze the algebraic case on a common cover. For a noninjective surjection of the curve onto itself we obtain an algebraic-curve or Lattès-map alternative.
\end{abstract}
\maketitle

\section*{Introduction}

A rational map can preserve many circles. Can a noncircular analytic
Jordan curve meeting its Julia set also be carried homeomorphically
onto itself? Eremenko posed this question in~\cite[p.~263]{E} and
on MathOverflow~\cite{MO}. The study of such curves goes back to Fatou~\cite{Fatou}.
For polynomials and entire functions Azarina~\cite{Azarina} proved
that the only possibilities are circles and level curves in Siegel
disks, as discussed in~\cite{E,ref1}.
For more recent work on curves obtained by rational semiconjugacy
see Sun~\cite{Sun}.

A generalized circle is a circle or a straight line completed by infinity.
We call a curve algebraic if, in a finite chart obtained by a Möbius
change, it lies in the zero set of a nonzero real polynomial in two
variables. An invariant Siegel disk or Herman ring is a component of
the Fatou set on which a conformal coordinate (a linearizer) conjugates
the map to an irrational rotation on a disk or annulus, respectively.
The level curves are the inverse images of concentric circles under
that coordinate. A Lattès map is induced by an affine endomorphism
of a complex torus through a finite quotient to the sphere.

For rational maps of degree at least two, Theorem~A gives a negative
answer. A nonsingular real-analytic Jordan curve mapped homeomorphically
onto itself is a generalized circle or a rotation level. Theorem~B
shows that an algebraic curve under these hypotheses must be a
generalized circle, even in a rotation domain. For a noninjective
surjection, Corollary~I.4.1 gives the alternative that the curve is
algebraic or the map is Lattès. Eremenko~\cite[Theorem~1 and
Corollary]{E} proved this alternative when the curve contains a
repelling periodic point and satisfies one further condition. It must
either contain no critical point and no neutral rational fixed point
or lie in the Julia set.

The proofs of \href{https://raw.githubusercontent.com/aadrianvv/kiwi-math-slopdrop/344a50131ba1ec5ae866493632848f8155d65eca/research/invariant-analytic-jordan/FULL-HOMEO.md}{Theorem~A} and \href{https://raw.githubusercontent.com/aadrianvv/kiwi-math-slopdrop/344a50131ba1ec5ae866493632848f8155d65eca/research/invariant-analytic-jordan/ALGEBRAIC-HOMEO.md}{Theorem~B} were in my repository
on 14 December 2026. Left to Solve~\cite{LTS} records a Lean refutation
of a formal version of the existence question on 21 December, credited
to magician-blue. The site's review of the statement was pending on
3 January 2027. Wang~\cite{Wang} proves Theorem~B under the additional
hypothesis that the restriction has no periodic points. Wang also
treats rational semiconjugacies injective on a circle.

We extend a Schwarz function along forward images of a collar of the
curve. The resulting surface gives algebraic dependence or a Lattès
map when the curve meets the Julia set. Expansion rules out the latter
for a homeomorphism. Part II uses a common cover to prove rigidity in
the algebraic case.

\Needspace{10\baselineskip}
\section*{Part I. From analytic invariance to algebraic dependence}
\setcounter{section}{0}
\renewcommand{\theHsection}{I.\arabic{section}}
\renewcommand{\thesection}{I.\arabic{section}}

\begin{mainthm} Let $f$ be rational of degree $d\ge2$ on the Riemann sphere. Suppose $C$ is a nonsingular real-analytic Jordan curve and $f$ maps $C$ homeomorphically onto itself. Then either

\begin{enumerate}
\renewcommand{\labelenumi}{(\alph{enumi})}
\item $C$ is a generalized circle; or
\item $C$ is a level curve of a linearizer in an invariant Siegel disk or Herman ring.
\end{enumerate}
\end{mainthm}

In particular, a noncircular such curve cannot even meet the Julia set. This gives a negative answer to the existence question in Eremenko (p.~263)~\cite{E} and his MathOverflow question~\cite{MO}. It also answers Question~1 of his 2025 problem note~\cite{Note} negatively: in that version the action is assumed topologically conjugate to an irrational rotation, and both circles and rotation-domain levels are excluded. In its terminology there are no \emph{analytic} degenerate Herman rings. This is specific to the analytic regularity: Fei Yang, Theorem A and the paragraph following it~\cite{ref1} gives smooth examples and explicitly distinguishes the analytic question.

We replace the Poincaré parametrization of Eremenko~\cite[pp.~264--265]{E} by a surface of forward image germs of a whole Schwarz collar. No periodic point, smooth conjugacy to a rotation, or noncriticality of the restriction is required.

\section{A surface carrying the entire curve}

In fact we first prove the following stronger reduction:
\[
 f(C)\subseteq C,\qquad C\cap J(f)\ne\varnothing
 \quad\Longrightarrow\quad C\ \text{is algebraic or } f\ \text{is Lattès}.       \tag{I.1}
\]
Here algebraic means contained in a real algebraic curve.

By a Möbius change put $C$ in the finite plane. On a connected collar $U$ of $C$ let $S$ be its holomorphic Schwarz function: $S(z)=\bar z$ for $z\in C$. This exists by local analytic straightening, uniqueness on overlaps at the curve and shrinking the collar. Put $f^*(w)=\overline{f(\bar w)}$ and
\[
 A=(f,f^*):(\mathbb P^1)^2\to(\mathbb P^1)^2,\qquad
 P_j(z)=A^j(z,S(z)),\quad z\in U,\quad j=0,1,\ldots .
\]
Take a separate copy $U_j$ of $U$ at each stage. At a parameter $z\in U_j$, take the pointed irreducible complex curve germ traced by $P_j$ near $z$. In the disjoint union of the $U_j$, identify parameters exactly when \emph{both the point and this image germ} agree, with the quotient topology. Denote the quotient by $X$, and the maps from the copies by $\iota_j$.

We check the surface construction, in particular that no closedness of the union of the images in the ambient product is needed.

\begin{itemize}
\item In centered local coordinates a parametrization has the form
  \[
  (t^k,\ \sum_{\ell\ge1}a_\ell t^\ell).
  \]
  Its first component is nonconstant since it comes from $f^j$. Dividing all exponents by the greatest common divisor $b$ of $k$ and the indices with nonzero coefficients gives a primitive parametrization in $s=t^b$. It is injective in a sufficiently small disk: none of the finitely many nonidentity rotations fixing the first monomial preserves the second series, so after shrinking there are no nonzero coincidences. It is regular off the center and parametrizes the irreducible image germ. Two primitive parametrizations of the same germ have invertible holomorphic change of variable, by matching on punctured neighborhoods and removing the singularities at the centers.
\item The quotient projection is open. In fact if an open parameter set contains a representative of a germ, its image contains all the pointed germs along a sufficiently small primitive disk there. At any other representative of that germ, a sufficiently small parameter disk therefore projects into the same image, by the preceding primitive identification. This proves openness by the definition of the quotient. Each small primitive disk thus supplies an open chart: in the corresponding parameter disk the identification is exactly by $t^b$, and the projection is continuous and open. These charts have holomorphic transitions. The quotient is second countable by openness and countability of the disjoint union.
\item For different image points, separate by disjoint ambient neighborhoods. For different germs at the same point, distinct irreducible curve germs have isolated intersection there (equivalently compare series after a common root substitution in the first coordinate). Choose small representatives meeting only at that point. Their open chart images in $X$ are disjoint since even at that point the germs differ. Thus $X$ is Hausdorff. Accumulation of other, unrelated sheets in the ambient space does not affect these separations.
\end{itemize}

The two coordinates give holomorphic maps $h,h_2:X\to\mathbb P^1$, with $(h,h_2)\iota_j=P_j$. In particular $\iota_0$ is an embedding with $h\iota_0=\mathrm{id}_U$. For $z\in C$ we have
\[
 \iota_j(z)=\iota_0(f^j(z)).                                         \tag{I.2}
\]
Indeed near $z$ the identity $(f^*)^j\circ S=S\circ f^j$ holds by analytic continuation from the real arc, since $f^j(C)\subseteq C$. As $f^j$ is open, this gives the entire Schwarz graph germ, even at critical points. Thus all the connected chart images $\iota_j(U)$ meet $\iota_0(U)$, so $X$ is connected.

Advancing one stage induces a holomorphic self-map $g$ of $X$:
\[
 g\iota_j=\iota_{j+1},\qquad hg=fh,\qquad h_2g=f^*h_2.                 \tag{I.3}
\]
Equal image germs remain equal under the finite ambient map $A$, so advancement is well-defined. It is continuous by the quotient topology, and holomorphic since in each primitive chart the holomorphic parametrization of the next stage is constant on the fibers of $t\mapsto t^b$ and hence factors holomorphically through this power. In particular (I.2) realizes the entire lifted curve $K=\iota_0(C)$ as a compact embedded circle with $g(K)\subseteq K$.

We also have a finite valence bound
\[
 \#g^{-1}(x)\le d^2\qquad(x\in X).                                  \tag{I.4}
\]
Indeed for $h(x),h_2(x)$ avoiding the respective critical values of $f,f^*$, the pointed image germ at $x$ has only $d^2$ possible inverse germs under $A$, each determining at most one point of $X$. Such $x$ are dense since both coordinates are nonconstant. More than $d^2$ distinct preimages of any other point would persist over an open set by taking disjoint neighborhoods and using openness of $g$. We need no surjectivity here.

\section{Normality and the non-hyperbolic alternatives}

Suppose $X$ is hyperbolic, with universal cover $\pi:\mathbb D\to X$. Choose a small simply connected disk $D\subset U$ about any point $z_0\in C$. Every $g^n\iota_0|_D$ lifts through $\pi$ to the unit disk. The lifts can be chosen to have their values at $z_0$ in a \emph{fixed compact subset} of $\mathbb D$: the projected values lie in $K$, which is covered by finitely many relatively compact subneighborhoods of covering charts, each with a chosen inverse sheet. Thus from every sequence we can extract locally uniformly convergent lifts by Montel, with limit still in $\mathbb D$ by the maximum principle and the basepoint bound. Composing with $h\pi$ gives local uniform convergence in the spherical metric of the corresponding iterates
\[
 h g^n\iota_0|_D=f^n|_D .
\]
This proves normality near every point of $C$ in the original coordinate, contradicting the Julia-set hypothesis of (I.1).

By uniformization, $X$ is therefore compact, or conformally $\mathbb C$ or $\mathbb C^*$. If compact, the two meromorphic functions $h,h_2$ are algebraically dependent. A nonzero polynomial relation restricts on $K$ to a relation in $z,\bar z$, giving (I.1).

In the noncompact cases (I.4) and the great Picard theorem extend $g$ to a rational map of the sphere: an essential singularity at a missing point would contradict the valence bound. If the degree were one, this Möbius map would permute the missing points, since their preimages must be missing. On $\mathbb C$ it would be affine, on $\mathbb C^*$ a scaling or $z\mapsto c/z$. On $\mathbb C$, a multiplier of modulus greater than one is impossible because $g^n(K)\subseteq K$ and $K$ has positive diameter; the remaining affine iterates are locally equicontinuous, with bounded translations by boundedness of a single orbit. On $\mathbb C^*$ an inversion has order two, and a scaling preserving the compact forward orbit constraint must have modulus one. In all cases the iterates have locally uniformly convergent subsequences with values in $X$ along any sequence, so (I.3) gives the same normality contradiction. In the affine contraction case the subsequential limit may of course be constant.

Thus the rational extension of $g$ has degree at least two. All missing points are exceptional for it, as their full backward orbits remain among the missing points. If both $h,h_2$ extend rationally we again get algebraic dependence. Otherwise restrict a non-rational coordinate to the sphere minus the full exceptional set of $g$, which contains all missing points. It still cannot extend rationally by the identity theorem. By (I.3) this is a holomorphic sphere-valued semiconjugacy to $f$ or to $f^*$. By Eremenko~\cite{E90}, in the formulation of Buff and Epstein~\cite[Theorem 2]{BE}, the target is an integral Lattès map. This gives the Lattès conclusion for $f$ in either case, and proves (I.1).

\section{The homeomorphic case}

Now suppose $f$ maps $C$ homeomorphically onto itself. If $C$ meets $J(f)$, use (I.1). A Lattès map expands the length metric descending from its Euclidean torus by $\sqrt d$ away from the finite branch and critical sets. The length of $C$ in this metric is finite and positive, since a cone point of order $s$ gives an integrable density of order $|z|^{1/s-1}$ in centered coordinates along the nonsingular analytic arc. The image traverses the same curve just once, contradicting expansion. Hence $C$ is algebraic, and the algebraic homeomorphism theorem of Part II makes it a generalized circle.

If $C$ misses $J(f)$, connectedness puts it in a single Fatou component $V$. Since $f(C)=C$, this component is invariant. No sequence of iterates can converge locally uniformly to a constant on $V$, as the images of the compact set $C$ all have the same positive diameter. By the classical classification of periodic Fatou components for rational maps, $V$ is a rotation domain, a Siegel disk or Herman ring. In linearizing coordinates the image of $C$ is a compact Jordan curve invariant under an irrational rotation. It contains a nonzero point, hence the entire centered circle of that radius by density of the orbit. One Jordan curve cannot properly contain another. This is exactly the asserted level-curve alternative.

\section{The non-injective onto case}

\begin{corollary} Under the same degree and curve hypotheses, if $f(C)=C$ and $f|_C$ is not injective, then $C$ is contained in a real algebraic curve or $f$ is a Lattès map.

\end{corollary}

Indeed, the Fatou-component argument in §I.3 uses only $f(C)=C$. If $C$ missed the Julia set, it would be a rotation level and the restriction would be injective. Thus $C$ meets the Julia set and (I.1) applies.

In Question~3 Eremenko~\cite{Note} asks which hypotheses of his
theorem~\cite{E} can be removed. By (I.1), if $f(C)\subseteq C$,
the condition $C\cap J(f)\ne\varnothing$ alone implies that $C$ is
algebraic or $f$ is Lattès. The preceding argument makes this intersection
automatic for noninjective surjections. For proper forward images
in the Fatou set, (I.1) gives no conclusion.

\Needspace{10\baselineskip}
\section*{Part II. The algebraic homeomorphism theorem}
\setcounter{section}{0}
\renewcommand{\theHsection}{II.\arabic{section}}
\renewcommand{\thesection}{II.\arabic{section}}

\begin{mainthm} Let $C$ be a nonsingular real-analytic Jordan curve in the sphere, contained in a real algebraic curve. Let $f$ be rational of degree $d\ge2$. If $f$ maps $C$ homeomorphically onto itself, then $C$ is a generalized circle.
\end{mainthm}

Müller, arXiv:1502.07336, Theorems 1.4–1.5~\cite{ref2} gives an obstruction for a two-factor construction and a descent theorem for complex decompositions of weakly injective real functions. We use the latter theorem. For the general semiconjugacy we use the orbifold and Galois-closure ideas of Pakovich; see his Theorems 2.7 and 3.1~\cite{Pak}, from~\cite{Pak20,Pak16} respectively. We include the needed arguments since we use a divisibility condition weaker than minimality, must make an enlarged orbifold compatible with both conjugation and the entire covering group, and require a simultaneous round metric on the final cover.

\section{Normalization and primitivity}

Put $f^*(z)=\overline{f(\bar z)}$. The Zariski closure of $\{(z,\bar z):z\in C\}$ in $\mathbb P^1\times\mathbb P^1$ is an irreducible algebraic curve: it is proper by hypothesis, and irreducibility follows by analytic continuation along $C$. Its normalization $Y$ carries the induced antiholomorphic involution from $(z,w)\mapsto(\bar w,\bar z)$ and the endomorphism $g$ induced by $(f,f^*)$. The graph along $C$ lifts to an embedded circle in the fixed locus of this involution. Indeed, even at a singular point the local analytic Schwarz graph of $C$ specifies a smooth complex branch, hence one point of the normalization, with first projection unramified. The lift is respected by $g$ by continuity from the smooth locus and $g$ acts homeomorphically there.

Let $h$ be the first projection. As $hg=fh$ (composition notation), $\deg g=d$. By Riemann–Hurwitz $Y$ has genus zero or one. In genus one $g$ expands the Euclidean metric of the torus by $\sqrt d$, impossible by the length of the lifted circle. Thus $Y$ is a sphere and we may make the involution ordinary conjugation; the lifted circle is the entire fixed circle $\widehat{\mathbb R}$. We have
\[
 fh=hg,\qquad g\in\mathbb R(z),\qquad
 \mathbb C(h,h^*)=\mathbb C(z).                                      \tag{II.1}
\]
The last equality holds because the two projections $h,h^*$ give the normalization map. Also $g|_{\widehat{\mathbb R}}$ is a homeomorphism, and $h$ is injective and unramified there.

Suppose $\deg h>1$. First,
\[
 \mathbb C(h,g)=\mathbb C(z).
\]
Otherwise a Lüroth generator $u$ gives a common right factor of degree $>1$. By Müller's Theorem 1.5 applied to the decomposition of $g$, postcomposing $u$ by a Möbius map makes it real. The theorem applies because a real homeomorphism on the circle has, in particular, a regular real argument whose image has no other real preimage. Then $u$ is also a right factor of $h^*$, contradicting (II.1).

Next $g$ has no exceptional point (a point with finite full backward orbit). Recall that such points form a completely invariant set of at most two points, permuted with full local degree. Indeed a finite backward orbit including its root must map bijectively to itself by counting preimages; the size bound follows by Riemann–Hurwitz. If the exceptional set is nonempty, some point $x$ in it is real: otherwise it consists of two conjugate points and a change sending them to zero and infinity turns the real line into a unit circle and $g$ into $c z^{\pm d}$, impossible on that circle. With a real exceptional point, all exceptional points are real. For a return $g^n(x)=x$, comparison of local degrees in (II.1) makes $h(x)$ fixed of full local degree for $f^n$. Hence $h^{-1}(h(x))$ is completely invariant under $g^n$ and consists entirely of exceptional points of $g$. This contradicts injectivity and absence of ramification of $h$ on $\widehat{\mathbb R}$.

\section{A covering carrying the full fiber symmetry}

Use the Galois closure of $h$ in ordered-tuple form. For $s=\deg h$, take an irreducible component of the curve of ordered tuples of all $s$ distinct elements of a generic fiber of $h$, and normalize its compact closure to $X$. Let $\pi:X\to Y$ be the first coordinate. Write $K$ for the permutations of coordinates preserving the chosen component, and $H$ for its subgroup fixing coordinate one. Then
\[
 X/H=Y \quad\text{via }\pi,\qquad X/K=\mathbb P^1 \quad\text{via }h\pi .
\]
Indeed, over the complement of the branch values, the tuple covering has disjoint components and any two tuples in a common fiber are related by a unique permutation, preserving the component if both tuples are there. The same holds fixing the first coordinate. In particular the groups act faithfully and $\pi$ has the same local degree $b(y)$ throughout its fiber over $y$.

By $\mathbb C(h,g)=\mathbb C(z)$, coordinatewise application of $g$ to a generic tuple again gives distinct entries, now over the image under $f$. Reorder them once, preserving coordinate one, to return to the chosen component. This is possible because each component projects surjectively to the first coordinate, so the components can be matched over the same generic first coordinate. We obtain a holomorphic map $G:X\to X$ with
\[
 \pi G=g\pi,\qquad Gk=\tau(k)G \quad(k\in K)
\]
for an automorphism $\tau$ of $K$: conjugate the permutations by that reordering. Surjectivity of the induced nonconstant map ensures the conjugated permutations preserve the component. The construction on generic tuples extends on the compact normalizations.

\section{A compatible enlargement}

Call a function $u:Y\to\mathbb N_{\ge1}$ equal to one off finitely many points a weight, and write $e_g$ for local degree. Say that it is compatible if
\[
 u(gy)\mid e_g(y)\,u(y)\qquad(y\in Y).                               \tag{II.2}
\]
The weight $b$ above is compatible, by local degrees in $\pi G=g\pi$. Pointwise least common multiples preserve (II.2). Put
\[
 \chi(u)=2-\sum_y(1-1/u(y)).
\]
Riemann–Hurwitz gives
\[
 (d-1)\chi(u)=\sum_y\left(\frac{e_g(y)}{u(gy)}-\frac1{u(y)}\right)\ge0.          \tag{II.3}
\]
In fact $\chi(u)>0$. Otherwise $u(gy)=e_g(y)u(y)$ everywhere. The corresponding flat cone metric has density comparable near each marked point to $|z|^{1/u(y)-1}$ in centered coordinates. To see it directly, put an unmarked point at infinity and take
\[
 ds=\prod_{u(y)>1}|z-y|^{1/u(y)-1}|dz|.
\]
This is regular at infinity since the exponents sum to $-2$. The log ratio of $g^*ds$ to $ds$ is harmonic off finitely many points and extends harmonically there by the local-degree equality. The ratio is constant. Its square is $d$ because pullback by a degree-$d$ map multiplies the finite total area by $d$. This contradicts the finite positive length of the real circle and homeomorphic action there. No symmetry of $u$ is needed for this exclusion.

We have $\chi(b)>0$, so $X$ is a sphere by Riemann–Hurwitz for $\pi$, since $\chi(X)=\deg(\pi)\chi(b)$. Call a weight good if its support (the points of weight greater than one) is empty, has two points of equal weights, or has at least three points. The quotient weight $b$ is good: for a nontrivial quotient with at most two branch values, the unbranched covering of the punctured sphere forces two branch values and equal full ramification there (equivalently use Riemann–Hurwitz). Good weights are closed under finite pointwise least common multiples.

There is a largest good compatible weight $m$ under pointwise divisibility. Indeed, (II.3) with strict positivity bounds the size of every support by three. Taking finite least common multiples shows their union still has size at most three. If the values at any point were unbounded, (II.2) would force unbounded values at each point of its full backward orbit, contradicting absence of exceptional points. Thus the required least common multiple is finite. In particular $b\mid m$ and $m(\bar y)=m(y)$ by reality of $g$.

On $X$ put
\[
 v(x)=m(\pi x)/b(\pi x).
\]
We claim $v$ is $K$-invariant. By the local-degree identity
\[
 e_g(\pi x)b(\pi x)=e_G(x)b(\pi Gx),
\]
compatibility of $m$ gives $v(Gx)\mid e_G(x)v(x)$. Thus
\[
 v'(x)=\operatorname{lcm}_{k\in K}v(kx)
\]
is compatible with $G$ as well, using $Gk=\tau(k)G$. Since $v'$ is $H$-invariant, $m'(\pi x)=b(\pi x)v'(x)$ is well-defined; by the same local-degree identity $m'$ is compatible with $g$.

Also $m'$ is good. It is a multiple of $m$, so this needs checking only for small supports. For $m=1$ it is immediate. If $m$ has two equal weights $r$, then either $\pi$ is unramified, hence Möbius, or $b$ has the same two points with equal weights $s_0=\deg\pi$, each with a single preimage. In either case $v$ is trivial or has just two equal weights, as a pullback with the indicated division. If $m'$ still has only two points of support, $v'$ cannot acquire any new marked preimages outside that pair of fibers. Thus $v'=v$ in this case and the two weights remain equal. This proves goodness. By maximality $m'=m$, proving the claim.

\section{A simultaneous round metric}

Use a finite spherical quotient $B:Z\to Y$ with $Z=\mathbb P^1$ and local degrees $m(Bz)$. It exists by the elementary spherical list: the trivial case, cyclic quotients with two equal weights, and triples $(2,2,n),(2,3,3),(2,3,4),(2,3,5)$ from the rotation groups of the dihedron, tetrahedron, octahedron and icosahedron. These exhaust the good weights of positive characteristic, and Möbius changes place up to three marked points arbitrarily.

We spell out the lifting rule used below. For a sphere map $A$ from a sphere with local degrees constant on each fiber, a nonconstant sphere map $D$ lifts through $A$ if at each point the local degree of $D$ is a multiple of the indicated degree of $A$ over its image. Indeed, outside inverse images of branch values, loops about each puncture have trivial monodromy on every sheet by that divisibility, and generate the fundamental group. The lift extends at punctures by local power coordinates. One can prescribe a sheet over a regular base value. In particular $A$ is a regular quotient: lift $A$ itself to obtain Möbius deck maps transitive on generic fibers. Two lifts of the same map differ by such a deck map. The analogous statement for antiholomorphic maps follows by conjugation of the source.

By $b\mid m$, write $B=\pi q$ with $q:Z\to X$ of local degrees $v(qz)$. Since $v$ is $K$-invariant, each $k\in K$ lifts through $q$ to Möbius transformations of $Z$; denote the group of these lifts by $\widetilde K$. Each element preserves $hB$. Real symmetry of $m$ also gives a lift $\sigma$ of conjugation through $B$, chosen to fix a point over a regular real value. It is an anti-Möbius involution since its square is a deck map fixing an unramified point.

These transformations need not a priori be isometries in the same round metric. To prove this, lift $Gq$ through $q$ by compatibility of $v$ and call the rational lift $L$, so
\[
 qL=Gq,\qquad BL=gB .
\]
For each $\tilde k\in\widetilde K$ lying over $k$, $L\tilde k$ and any lift of $\tau(k)$ composed with $L$ have the same $q$-projection. They differ by a deck map of $q$, so $L\tilde k=\tilde k' L$ for some $\tilde k'\in\widetilde K$. Also $L\sigma$ and $\sigma L$ have the same $B$-projection, so they differ by a deck map of $B$. Every such deck map lies in $\widetilde K$ since $\pi q=B$ and $\pi$ is the quotient by $H$. Therefore in the group $\mathcal D$ generated by $\widetilde K$ and $\sigma$, for every $a$ there exists $a'\in\mathcal D$ with
\[
 La=a'L.
\]
This relation holds also with every iterate of $L$ (changing $a'$). Hence $\mathcal D$ preserves the critical set of each iterate. Some such set contains at least three points: $L$ has no exceptional point, since a full-degree periodic return for $L$ would project by $B$ to one for $g$ by comparing local degrees. Thus any critical point has infinite backward orbit. Since Möbius transformations are determined by three images, $\mathcal D$ is finite, allowing also the antiholomorphic coset.

In suitable Möbius coordinates this whole finite group acts by spherical isometries: for instance lift the transformations to linear or antilinear maps on $\mathbb C^2$ with determinant modulus one for their matrix parts, then average the squared Hermitian norm (the phase ambiguity has no effect). Hence the fixed locus of $\sigma$ is a great circle $E$, and $B(E)\subset\widehat{\mathbb R}$.

\section{The intersection obstruction}

For any $\tilde k\in\widetilde K$ there exists $z\in E$ with $\tilde k z\in E$, because two great circles intersect. Since $hB\tilde k=hB$ and $h$ is injective on $\widehat{\mathbb R}$, we have $B(\tilde k z)=B(z)$. Moreover $h$ is unramified there. Thus the same equality holds on a neighborhood of $z$ by local injectivity of $h$, hence everywhere. Projecting to $X$, this implies $\pi k=\pi$ for every $k\in K$. So $K=H$, contradicting $\deg h>1$.

We conclude that $h$ is Möbius, and $C=h(\widehat{\mathbb R})$ is a generalized circle.

\Needspace{10\baselineskip}
\section*{Declarations}
\declaration{Formal verification and availability}
Lean verifies Theorem~A (\texttt{invariant\_jordan\_curve}) and
Corollary~I.4.1 (\texttt{noninjective\_jordan\_curve}), both for
$f(C)=C$. The formal Lattès alternative gives a surjective holomorphic
map $H$ to the sphere with periods $1,\tau$, $\Im\tau\ne0$, satisfying
$H(az+b)=f(H(z))$ for some integer $a$ with $|a|\ge2$ and real $b$.
The supplement verifies (I.1) under forward inclusion and Theorem~B
even when the curve lies entirely in the Fatou set. In the Lattès
case it constructs a compact complex torus and a finite-to-one
holomorphic quotient onto the sphere. It makes no separate claim
that the fibers are the orbits of a finite group.
The formal proof avoids the ordered-tuple cover in Part~II and shows
that a product of two reflections has finite order. In Corollary~I.4.1 a second, nonreal period gives the
Lattès case. When all periods are real, a commutator argument
shows that the curve is algebraic. The original Lean proof reached the main branch of
the repository on 27 December 2026.
The \href{https://raw.githubusercontent.com/aadrianvv/kiwi-math-slopdrop/a2cbd60fc492fa720af9c47481b97e2d5d6dc445/formalization/R405-SCOPE.md}{formalization notes}
in the \href{https://raw.githubusercontent.com/aadrianvv/kiwi-math-slopdrop/a2cbd60fc492fa720af9c47481b97e2d5d6dc445/results/analysis-probability-and-optimization/r405-analytic-invariant-jordan-curves/PROOF.md}{archived version}~\cite{Archive}
describe the original verification. The package contains 296 Lean
source files. The replay reconstructs 43 further modules from pinned
versions of RiemannDynamics and RMT4.

\kiwideclarations{Archive}{Theorems~A and~B, (I.1) and Corollary~I.4.1 in the forms described above}{OpenAI's GPT-6.3 Astra drafted and revised the manuscript. Anthropic's Claude reviewed three successive drafts.}

\end{document}